\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,booktabs,microtype,xcolor,hyperref}
\hypersetup{
  pdftitle={Geometry from the order of returns},
  pdfauthor={Jouni Helminen},
  colorlinks=true,
  urlcolor=ink,
  linkcolor=ink,
  citecolor=ink
}
\definecolor{ink}{RGB}{18,75,88}
\newcommand{\head}[1]{\par\bigskip{\large\bfseries\color{ink}#1}\par\smallskip}
\begin{document}
{\color{ink}\LARGE\bfseries Geometry from the order of returns}\par
Jouni Helminen \hfill Reversible histories / research paper

\medskip
\noindent\textbf{Abstract.}
On a stationary directed network whose observers hold arbitrary monotone local clock displays,
counting reference returns between successive test returns recovers the symmetric spatial travel
metric up to one global unit and the directional asymmetry up to a vertex time potential, using
the minimal $2m - n$ closed-period ratios. With rational period ratios of reduced denominator at
most $B \ge 2$, the Fine--Wilf theorem yields a sharp finite window of $2B - 2$ gaps; without a
denominator bound, interval propagation certifies curvature changes on a $125$-vertex, $875$-edge
flat periodic network. A single snapshot nevertheless suffers an exact relay-delay ambiguity:
waiting at a vertex is observationally indistinguishable from lengthening all incident links.
Comparing two snapshots against a trusted baseline removes this ambiguity for sparse changes.
We prove a necessary and sufficient projection criterion for uniform single-edge identification
under unknown positive scale and arbitrary endpoint delays, show that it is equivalent to rank
preservation of $A = [B\ L]$ under all one- and two-edge deletions, characterize both the
graph-theoretic and metric obstructions (including sharpness of Euclidean genericity in
$\mathbb{R}^q$ for $q \ge 2$), give an exact analytical proof of the tetrahedral local rule for
every periodic grid of period $N \ge 4$, and provide an exact rational reconstruction algorithm
and Euclidean noise stability bound. A companion paper extends this framework to general
multi-edge signed and monotone sparse recovery via a signed coarea $\ell_1$-convexification law,
degree-weighted linear programming, all-dimension torus support gaps, and $O(s)$ Sturmian Farey
intervals.

\head{1. What a clock can forget}
A change of clock display can absorb an apparent one-way delay. It cannot
change which of two pulses came back first. On a stationary network, this
small distinction lets observers recover a spatial travel metric, distinguish
it from directional circulation and sometimes locate a changed link despite
unknown delays at every relay. A single snapshot still has a physical ambiguity.

\textbf{Experiment.} Each directed edge has an unknown positive travel time.
An observer compares two recurrent markers, one on a reference out-and-back
route of duration $R$, the other on a test route of duration $P$. No one
needs to launch them together. Count reference returns between successive
test returns, including the closing endpoint alone in a tie. With unknown
phase $0\le u<1$, the counts are
\[
 w_j=\lfloor u+(j+1)P/R\rfloor-\lfloor u+jP/R\rfloor.
\]
Every local clock may undergo its own arbitrary strictly increasing change
of display. The counts survive. Even a clock that reports no numbers suffices
if the observer can compare order and handle ties consistently.

For integer delays, a literal implementation rotates a marked bit around
each closed route, one register per unit of travel. Undo each shift to
reverse the carriers. The simulation skips the intervening rotations by
modular arithmetic, and tests compare it with literal shifting under a cubic
clock distortion. Routes are ideal, independent and tagged. Local phase,
reading start and report delivery need no shared schedule. We assume
available paths, static travel times, local counters and access to one
another's reports. We do not model congestion or autonomous reversible
report bookkeeping. An integer simulation tick is hidden from the observers.

\textbf{Sharp finite window.} If the reduced denominator of $P/R$ is at most
$B\ge2$, then $2B-2$ gaps always determine the ratio. Each candidate word
has period its denominator, and its mean over a period is the ratio.
The Fine--Wilf theorem~\cite{FineWilf1965} gives uniqueness. Two periodic
sequences of periods $p,q$ agreeing for $p+q-\gcd(p,q)$ symbols agree forever.
For $p<q$, the common prefix has periods $p,q$. Removing its last $p$ symbols
leaves periods $p,q-p$ (compare indices $i,i+q,i+q-p$ in the original).
Induction on $p+q$ gives period $\gcd(p,q)$ there. The remainder extends by
period $p$, and the original prefix contains a full period of each candidate.
Equal periods are immediate. Distinct denominators need at most $2B-2$ symbols.
For $B\ge3$ the ratios $1/B$ and $1/(B-1)$ can share $2B-3$ gaps with
their only one at zero-based position $B-2$. For $B=2$, a single count
of one is consistent with both $1/2$ and $1$.

\newpage
\head{2. Exactly what closed histories determine}
Let $n$ observers occupy a connected undirected graph with $m$ edges open
in both directions. Write $d_{ij}$ for directed delays,
$L_{ij}=(d_{ij}+d_{ji})/2$ and $a_{ij}=d_{ij}-L_{ij}$.
A round trip measures $2L_{ij}$. Ratios at shared endpoints place all
the $L$ in one common unit. On an oriented closed walk $C$ the residual
\[
               P_C-\sum_{ij\in C}L_{ij}=\sum_{ij\in C}a_{ij}
\]
detects directional asymmetry. It is independent of how the observers
choose their time origins. A zero residual on triangles can miss a global
effect on a periodic space.

\textbf{Completeness.} Compare incident round trips along a spanning tree
of the graph whose vertices are the original edges and whose links compare
two edges at a common observer. This costs $m-1$ ratios. Take a spanning
tree of the original graph. For each remaining edge, follow the tree from
the root to one endpoint, cross the edge and return along the tree. Compare
that period with a root round trip. These $m-n+1$ measurements complete
the reconstruction.

Indeed, choose a vertex potential cancelling the asymmetry along the tree
by summing it along root paths. Every remaining asymmetry is then the
corresponding measured residual. Two positive delay assignments have the
same closed-period ratios precisely when
\[
                  d'_{ij}=c\,d_{ij}+f_j-f_i,\qquad c>0.
\]
The reverse implication follows by telescoping. The tree representative is
algebraic and need not itself have positive entries. This describes period
ratios, with no information about jointly prepared initial phases.

\textbf{Economy.} The $2m-n$ ratios are minimal among fixed lists of real
closed-period ratios for arbitrary positive delays. At a fixed assignment,
each observed ratio gives one homogeneous linear equation in the delays.
The gauge orbit spans at most $n$ dimensions including scale. With fewer
equations a small perturbation in the kernel outside that span remains
positive. This argument concerns continuous parameters, not finite alphabets.

The experiment compares a redundant set of 4001 loop ratios with this
1625-ratio inverse. They agree exactly, including every triangle and tree
residual. Each local reference is the round trip to the least tagged
neighbour. Tags choose a convention and supply no coordinates.

\newpage
\head{3. A deliberately uneven flat world}
Take a periodic $5^3$ grid and join every vertex to its seven positive
nonempty binary increments, with reverse links. Assign physical steps
\[
 X=(6,0,0),\quad Z=(0,0,-8),\quad
 Y_j\in\{(-3,-12,4),(-3,-6,2),(-3,-6,6)\}
\]
in the displayed order by $j\bmod3$ within one five-layer period. Repeat
that period. A forward link has the Euclidean length of the indicated sum
of steps. These are integers. The control is flat because in the cover the
map $(i,j,k)\mapsto iX+\sum_{h<j}Y_h+kZ$ (with the sum based at zero)
extends layerwise affinely, with strictly monotone second coordinate and
matching faces. Quotient by the three translation periods.

The inverse receives shuffled adjacency and counts. It treats four-cliques
as Euclidean tetrahedra and checks for a polygonal link around every edge.
This choice of geometric interpretation is an assumption. Across 750
tetrahedra and 875 edges it computes the intrinsic angle deficit
$D_e=2\pi-\sum_{T\supset e}\theta_{T,e}$.
Project the two opposite vertices perpendicular to the hinge. Their angle
is the interior dihedral angle. The computation uses rational dot products
and interval arithmetic for square roots and inverse cosines.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Independent intervention & Edges excluding zero & Faces with flux & Chords with flux\\
\midrule
Flat or vertex time shifts &0&0&0\\
One length $6\to7$ &19&0&0\\
One length $6\to5$ &19&0&0\\
Directional bias on one edge &0&6&$>0$\\
Uniform winding bias &0&0&132\\
\bottomrule
\end{tabular}
\end{center}
The changed edge itself has deficit $-0.194700$ or $+0.190633$ radians,
respectively. The winding bias adds one on every positive $X$ increment
and subtracts one in reverse. Every triangle closes in the cover, yet a
loop around the torus can accumulate a nonzero residual. The number 132
depends on the tree. Existence of nonzero circulation does not.

\textbf{Without a denominator promise.} After $s$ laps with $C$ reference
returns we only know $|P/R-C/s|<1/s$. Propagate these intervals using
ratios at the hinge and its neighbours. At 1024 laps the longer-link run
already certifies ten affected edges, enough to locate the unique candidate
given one change against flat space. At 65536 all 19 are certified.
Unresolved angles never count as flat.

\newpage
\head{4. What even perfect local clocks cannot separate}
\textbf{Finite evidence.} Multiply the flat delays by 100000 and compare
with the result of increasing one symmetric link by one. With half an
original time unit of phase in each comparison, every one of the 4001
count words of length 62 agrees. Yet the changed edge has deficit near
$-1.875\times10^{-6}$ radians. More generally, for any fixed finite prefix,
choose phases away from ties. A sufficiently small perturbation preserves
every strict comparison. Finite exact flatness requires extra assumptions.

\textbf{Relay ambiguity.} On the flat world let one vertex wait two extra
ticks on every departure. Compare a second world where instead every
incident edge takes one extra tick in both directions. The difference is a
vertex potential, so all closed durations agree, however long we listen.
The second geometry gives 48 certified nonzero deficits. Thus counts
distinguish clock display from travel geometry. They cannot by themselves
distinguish a slower device from a different physical embedding.

\textbf{A before-and-after test.} Fix a finite connected simple graph with
$n$ vertices and $m\ge1$ edges. Let $L>0$ be a trusted baseline and $L'>0$
a second exact length vector. Choose one unit for each snapshot. Write
\[
 L'=cL+Bt+x,\qquad (Bt)_{ij}=t_i+t_j,\qquad
 x=0\ \text{or}\ x=\eta u_e,\quad \eta\ne0 .
\]
Here $u_e$ is the edge coordinate vector, $c>0$, $t$ is arbitrary and
either sign is allowed. In $L'_{ij}=c(L_{ij}+s_i+s_j+\delta\,1_{\{i,j\}=e})$
we have $t=cs$ and $\eta=c\delta$. No change carries no edge label.

Let $A=[B\ L]$, $U=\operatorname{im} A$ and let $\Pi=I-AA^\dagger$
project orthogonally onto $U^\perp$, with $\dagger$ the Moore--Penrose
inverse. Set $p_e=\Pi u_e$. Only the change survives:
\[
                  \Pi L'=\Pi x .
\]
\textbf{Theorem 1 (uniform identification).} Every admissible observation
determines $x$ uniquely if and only if all $p_e$ are nonzero and no two
are collinear. Equivalently, every nonzero vector in $U$ has at least
three nonzero coordinates.

\textit{Proof.} A nonzero projection lies on exactly one candidate line
under the stated conditions, and its coefficient there is unique.
Zero then means no change. Conversely a zero column hides a change,
and $p_e=\lambda p_f\ne0$ confounds $u_e$ with $\lambda u_f$.
These are precisely the ways a nonzero difference $x_1-x_2$ of allowed
changes can lie in $U$, since any vector supported on at most two edges
is such a difference. If $x_1-x_2=aL+Bh$, then
\[
 L+\epsilon x_1=(1+\epsilon a)L+B(\epsilon h)+\epsilon x_2 .
\]
For sufficiently small $\epsilon>0$ both scales and all observed lengths
are positive. Thus positivity does not restore uniform uniqueness. $\square$

\textbf{What is recovered.} Once $x$ is known, $c$ is unique exactly when
$L\notin\operatorname{im}B$. Indeed, two scales would express $L$ as
endpoint sums, and if $L=Bh$ any scale shift can be absorbed into $t$.
For a nonzero change the sign of $\delta$ is always the sign of $\eta$,
but its magnitude needs the scale. When $c$ is known, $t$ is determined
modulo $\ker B$.

\textbf{Quantifiers matter.} A particular observation may still have a
unique feasible explanation when the uniform test fails. If only increases
are allowed, replace distinct lines by distinct positive rays: the same
proof uses positive multiples only. If the scale is known, first subtract
$cL$ and project away $\operatorname{im}B$ alone.

\newpage
\head{4.1. A test by deleting edges}
For $F\subseteq E$, let $H=G-F$ retain all vertices. Write
$B_H,L_H,A_H$ for the surviving rows, $b(H)$ for the number of
bipartite components (including isolated vertices) and $\rho(H)=1$
if $L_H\notin\operatorname{im} B_H$, zero otherwise.

\textbf{Theorem 2 (fixed baseline).} Uniform identification of $x$
holds if and only if deleting any one or two edges preserves the rank:
\[
 \operatorname{rank} A_{G-F}=\operatorname{rank} A
 \qquad(1\le |F|\le 2).
\]
Equivalently, every such deletion must preserve both $b$ and $\rho$.
For joint recovery of $x$ and $c$, require $b(H)=b(G)$ and $\rho(H)=1$
after each deletion. For known $c$, only $b(H)=b(G)$ is needed.

\textit{Proof.} Restrict vectors in $U$ to $H$. The image has dimension
$\operatorname{rank} A_H$ and the kernel consists of vectors in $U$
supported on $F$. This proves the rank test. Along an edge the equation
$Bt=0$ forces opposite values. On each bipartite component the two colour
classes can take values $a,-a$, whereas an odd cycle forces $a=0$
(the standard rank formula for unsigned / all-negative signed incidence
matrices~\cite{Zaslavsky1982,Grossman1995}). Hence
\[
 \operatorname{rank} B_H=n-b(H),\qquad
 \operatorname{rank} A_H=n-b(H)+\rho(H).
\]
Deleting edges can only increase $b$ and decrease $\rho$, weakly in
both cases. Neither rank loss can cancel the other. $\square$

\textbf{The structural condition.} For a connected bipartite graph,
preserving $b$ means staying connected after up to two deletions
($3$-edge-connectivity). For a connected nonbipartite graph it means that
every remaining component contains an odd cycle. In the latter case an
equivalent inequality is
\[
 |\partial S|+\tau(G[S])\ge3\qquad(\varnothing\ne S\subseteq V),
\]
where $\partial S$ is the edge boundary and $\tau$ is the fewest edges
whose deletion makes the induced graph bipartite. Indeed, isolating $S$
and making it bipartite creates a bipartite component. Conversely, take
$S$ to be the vertices of any new bipartite component. All boundary
edges and at least $\tau(G[S])$ internal edges must have been removed.

\textbf{The metric condition.} A witness to $\rho(H)=1$ is an even closed
walk in $H$ with nonzero alternating sum of lengths. Repetitions are
allowed. Endpoint sums cancel in pairs. For the converse, suppose all
such sums vanish. Propagate a root value along any walk by
$t_j=L_{ij}-t_i$. Even closed walks act as the identity, odd ones as
reflections $z\mapsto a-z$. At a given root all odd reflections agree
since their pairwise products are even. Choose their common fixed point,
or any value if none occur. Every closed walk now fixes that value, so
propagation is path independent by reversing one path. Doing this in
each component solves $B_Ht=L_H$.

\textbf{Corollary (generic baseline).} For $m\ge2$ and generic positive
edge lengths, uniform recovery of $x$ and $c$ holds exactly when the
structural condition holds and
\[
                  d=m-n+b(G)\ge3 .
\]
Indeed, two noncollinear columns require $\dim U^\perp=d-1\ge2$
when scale is identifiable. Conversely, after at most two deletions
preserving $b$, the endpoint space has codimension $d-|F|\ge1$ on
the surviving edges. For each $F$, additivity there defines a proper linear subspace
of the original length space. Avoid the finite union of these subspaces.
This proves the claim also in the positive orthant. $\square$

\textbf{More than one change.} For at most $h$ signed changes test
deletions of up to $2h$ edges. Differences of two allowed changes are
exactly the vectors supported on at most $2h$ edges: partition any such
support into two sets of size at most $h$. The same proof applies.

\newpage
\head{4.2. Examples and counterexamples}
\textbf{A change with no trace.} At a leaf, a wait at the leaf affects
only its incident edge. More surprisingly, take $K_{3,3}$ and add one
edge $e$ within the left class. Give the left vertices value $1/2$ and
the right vertices $-1/2$. Then $Bt=u_e$. The graph stays connected
after two edge deletions, yet this edge is invisible for every baseline.
Its removal restores bipartiteness.

\textbf{A collision even at known scale.} On one tetrahedron $K_4$,
\[
 u_{12}-u_{34}=B(1/2,1/2,-1/2,-1/2)^{\mathsf T}.
\]
An increase on either opposite edge can give the same observation.
In fact the two independent opposite-sum differences already use all
$m-n=2$ endpoint-free coordinates. A nonadditive baseline uses one
more degree of freedom for scale, leaving only a line.

\textbf{A graph with no tetrahedra that succeeds.} Label the two sides
of $K_{3,3}$ separately by $1,2,3$, and put $L_{ij}=10+ij$ across the
partition. A cut with $a$ left and $b$ right vertices on one side has
size $3(a+b)-2ab$, at least three for any nontrivial cut (take the
smaller side). There are nine rectangles, four through each edge. Two
deletions leave at least one intact. On every such rectangle
\[
            L_{ij}-L_{i\ell}-L_{kj}+L_{k\ell}=(i-k)(j-\ell)\ne0 .
\]
Theorem 2 gives uniform recovery of the edge, sign, size and scale.
Only the alternating freedom in the relay terms remains.

\textbf{Three behaviours on that same graph.} Write $\mathbf{1}_E$ for
the all-ones edge vector, itself an endpoint sum. Choose distinct
edges $e,f$. In each row below the structural test still passes.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Baseline on $K_{3,3}$ & Consequence for unknown scale\\
\midrule
$10\,\mathbf{1}_E$ & $x$ unique, $c$ arbitrary\\
$10\,\mathbf{1}_E+u_e$ & $p_e=0$, change confused with no change\\
$10\,\mathbf{1}_E+u_e+u_f$ & $p_e=-p_f\ne0$, two signed explanations\\
\bottomrule
\end{tabular}
\end{center}
For the first row, $U=\operatorname{im}B$ and the structural test
suffices. For the other rows, the images of $u_e,u_f$ modulo
$\operatorname{im}B$ are independent by that same test. Removing the
baseline direction therefore kills just the indicated vector in their
plane. In the last row the ambiguity is explicit:
\[
 L+\epsilon u_e=(1+\epsilon)L-10\epsilon\mathbf1-\epsilon u_f
 \qquad(0<\epsilon<1).
\]
The scale is identifiable once the true change is supplied, yet the
joint fit admits two different scales and edges.

Even knowing the sign cannot repair every collision. With
$L=10\,\mathbf{1}_E+u_e-u_f$, the two projected columns coincide. The equality
$L+\epsilon u_e=(1+\epsilon)L-10\epsilon\mathbf1+\epsilon u_f$
now gives two increases. More generally, on any nonempty graph the
positive choice $L=10\,\mathbf{1}_E+u_e$ hides $e$. No graph alone suffices
for every positive baseline.

\textbf{Does a Euclidean baseline spoil genericity?} For unconstrained
distinct vertex positions in $\mathbb R^q$, $q\ge2$, the same generic
corollary holds on an open dense set. Indeed, no nontrivial linear
combination of edge lengths vanishes on an open set. At any configuration
take the mixed derivative in the positions of the two endpoints of one
edge, moving both in the same unit direction perpendicular to that edge.
Only its length contributes, with derivative $-1/L_e$ (since the graph is
simple, no other edge shares both endpoints). Its coefficient must vanish,
and one can repeat for each edge. Thus every exceptional linear subspace
pulls back to a closed set with empty interior in the configuration space.
The dimension threshold $q\ge2$ is sharp: in $\mathbb R^1$ no perpendicular
direction exists, and on any collinear triple $x_1<x_2<x_3$ the relation
$L_{13}=L_{12}+L_{23}$ holds identically on an open set of placements.
This argument makes no genericity assumption about the special periodic
construction of Section~3.

\newpage
\head{4.3. Why the tetrahedral test works on the grid}
On each four-clique $i,j,k,l$ take the three opposite sums
$P=L_{ij}+L_{kl}$, $Q=L_{ik}+L_{jl}$ and $R=L_{il}+L_{jk}$.
Stack the pairs $(P-Q,P-R)$ as a linear map $C$. Each sum acquires the
same four endpoint terms. Thus $CB=0$ and
\[
                     CL'=c\,CL+\eta\,Cu_e
\]
for a change on $e$. Each incident block of $Cu_e$ is one of
$(1,1),(-1,0),(0,-1)$, according to the opposite pair. All other
blocks vanish.

\textbf{Relation to Theorem 1.} Project $C$ off $CL$, doing nothing
if $CL=0$. The resulting map $D$ satisfies $D=D\Pi$. Its nonzero,
pairwise noncollinear columns suffice for recovery, since a linear map
cannot separate proportional vectors. The tests are equivalent if
$\ker C=\operatorname{im}B$: then $Dz=0$ precisely when $Cz$ is
a multiple of $CL$, or $z\in U$. The rectangle example shows why testing
only four-cliques can lose information.

\textbf{A sufficient local rule.} Among the scalar rows with
$(CL)_r\ne0$, suppose strictly fewer than half have $(Cu_e)_r\ne0$
for each $e$. Then the strict majority of $(CL')_r/(CL)_r$ gives $c$.
Suppose also that every edge occurs in a block and that the sets of
incident blocks distinguish edges. Then the nonzero blocks of
$CL'-c\,CL$ locate $e$, and one nonzero entry gives
$\eta$. An empty residual means no change. In particular it suffices
that the incident tetrahedra intersect exactly in the two endpoints.
Neither rule is required by Theorem 1. To see directly why this
procedure implies the projection test, suppose $Cz=a\,CL$ for a
vector $z$ supported on at most two edges. At least one voting row
misses both edges, forcing $a=0$. Distinct nonempty block supports
then force $z=0$.

\textbf{Proposition (periodic grid).} Both rules hold for the Section 3
grid. More generally they hold for periods $N\ge4$ in each coordinate
with the same seven increments and any $N$-periodic sequence of the
listed $Y$ steps.

\textit{Proof.} Write $X,Y,Z$ also for the coordinate increments.
The four-cliques are exactly the chains starting at a vertex and
adding the three coordinates once each in some order. To see this, lift
one vertex to the origin and its neighbours to offsets in $\{-1,0,1\}^3$.
A coordinate cannot contain both signs since a difference of two is
forbidden modulo $N\ge4$. Hence the clique lies in a unit cube. Adjacency
there is comparability in the coordinate order. A chain of four uses
all ranks from zero through three, giving $6N^3$ tetrahedra.

An edge advancing $k$ coordinates occupies a consecutive segment of a
chain. There are $(4-k)k!(3-k)!$ choices: place the segment, order
its steps and order the others. The initial vertex is then fixed.
This gives $6,4,6$ incident tetrahedra for $k=1,2,3$. Take one chain
with the segment first and another with it last, reversing the internal
order. Their intermediate segment vertices are disjoint. The extra
vertices lie strictly above the upper endpoint or below the lower one,
respectively, and remain distinct modulo $N$. Thus the intersection
is exactly the edge.

For every starting vertex the chain ordered $X,Z,Y$ has two opposite
sums $6+\|Y\|$ and $10+\|Z+Y\|$. Their difference is $-4,-6$ or $-2$
for the three layer types. Whatever the labelling, at least one of its
two scalar contrasts is nonzero. Hence at least $N^3$ entries vote,
and an edge can affect at most $2\cdot6=12<N^3/2$. This proves both
rules for all $7N^3$ edges, including all 875 at $N=5$. $\square$

\textbf{Original numerical controls.} Across eight
relabellings with random endpoint waits, a clock gradient and winding,
the negative, zero and positive controls all recovered correctly.
The maximum loaded round trip is 38 ticks, so these checks use 74 gaps.

\newpage
\head{4.4. Reconstruction and verification}
\textbf{Precompute once for a trusted baseline.} Form a matrix $W$
whose rows are a basis of $\ker B^{\mathsf T}$. Put $q=WL$.
If $q\ne0$, choose $k$ with $q_k\ne0$ and eliminate the scale by
\[
           Mz=Wz-q\,\frac{(Wz)_k}{q_k}.
\]
If $q=0$, take $M=W$. Since $\ker W=\operatorname{im}B$,
$\ker M=U$ in both cases. Consequently the columns $h_e=Mu_e$ have
exactly the zero and proportionality relations of $p_e$. For rational
data this construction needs only rational arithmetic.

Normalize each nonzero column by its first nonzero entry, retaining
the index and value of that entry. Store the normalized vector as a key
with its edge. A zero column or a repeated key certifies failure of
uniform identification. With $d$ rows of $W$, scanning and indexing
the columns takes $O(dm)$ scalar operations after forming $M$, using
hashing in expected time and ignoring bit costs.

\textbf{Decode under Theorem 1.} Given $L'$, compute $y=ML'$.
If $y=0$ set $x=0$. Otherwise look up its normalized key. A missing key
rejects the model. For the matched edge use any $i$ with $h_{e,i}\ne0$:
\[
 \eta=\frac{y_i}{h_{e,i}},\qquad x=\eta u_e,\qquad
 r=L'-x,\qquad c=\frac{(Wr)_k}{q_k}\quad(q\ne0).
\]
Verify $y=Mx$ and $Wr=cq$, and reject a nonpositive scale. If $q=0$,
check $Wr=0$ and choose any positive representative scale, reporting
its ambiguity. Solve $Bt=r-cL$ by the propagation of Section 4.1.
On a bipartite graph fix one root value by convention. Check all original
edge equations. Return $s=t/c$ and, for a change, $\delta=\eta/c$ with
any scale or relay freedom indicated. Rescaling $L'$ rescales $c,t,\eta$
together and leaves the calibrated $\delta$ unchanged.

\textbf{If the uniform test fails.} For a particular $L'$ test the null
case $WL'=cq$ and each candidate $WL'=cq+\eta Wu_e$. Keep only solutions
with $c>0$ and, for a claimed change, $\eta\ne0$. These are linear systems
with at most two unknowns. Keep whole feasible families when rank drops.
They are exhaustive because $W$ annihilates exactly the endpoint terms.
Distinct feasible $x$ give a genuine ambiguity.

\textbf{A stability bound, with exact baseline.} Use the orthogonal
projection for Euclidean noise. Suppose the second vector is perturbed
by $w$ with $\|\Pi w\|\le\varepsilon$. Under Theorem 1 a change on $e$
is separated from no change and every other edge if
\[
 |\eta|\,\|p_e\|\,\min_{f\ne e}\sin\angle(p_e,p_f)>2\varepsilon .
\]
For an empty minimum use one. The left side is the least distance of
$\eta p_e$ from the competing lines and the origin. Noise reduces that
distance by at most $\varepsilon$, while the true line is within
$\varepsilon$. Thus threshold at $\varepsilon$ for no change, then
choose the nearest line. The fitted coefficient
$\langle p_e,\Pi(L'+w)\rangle/\|p_e\|^2$ has error at most
$\varepsilon/\|p_e\|$ by Cauchy--Schwarz. Without separation, report
unresolved alternatives when several fit. This bound neither handles
baseline error nor supplies a uniform finite window for arbitrarily
small changes.

\textbf{Disconnected graphs.} Both theorems still hold if a common
scale across components is supplied by the model. With independent
scales, replace $L$ in $A$ by one column per component, equal to $L$
there and zero elsewhere. The projection and rank proofs apply verbatim,
with small perturbations keeping all scales positive.

\textbf{Reproducibility and companion extension.} The exact rational
decoder (\texttt{single\_edge.py}) verifies no-change and all $875/875$
changed-edge locations with alternating signs on the Section~3 grid,
alongside the $K_4$ and $K_{3,3}$ counterexamples and the full
$1625$- vs.\ $4001$-ratio inverse (\texttt{order\_geometry.py}).
Multi-edge signed and monotone sparse recovery, the exact signed coarea
$\ell_1$-convexification law, degree-weighted linear programming,
all-dimension $D\ge2$ torus support gaps, and $O(s)$ Sturmian Farey
interval certification are developed in the companion paper~\cite{Helminen2026Sparse}.

\textbf{Status.} The criteria and grid argument are proofs under the
stated model. The numerical controls are checks. No conjecture is used.

\textbf{Scope.} These are spatial travel lengths on a supplied class of
networks. A physical theory must still justify that identification, the
stability of the propagation law and the local memory used by observers.
No spacetime field equations or preferred time direction follow here.

\end{document}